\documentclass[11pt,a4paper]{article}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{24,65,96}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Subgame perfection in finite positive recursive games},
pdfauthor={Dimitris Moustakas}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\osc}{\operatorname{osc}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\begin{document}
\begin{center}
{\LARGE\bfseries Subgame perfection in finite positive recursive games\par}
\medskip
{\large Dimitris Moustakas\par}
\end{center}

\begin{abstract}
Every finite recursive game with nonnegative terminal rewards
admits a subgame-perfect $\eps$-equilibrium in independent
behavioral strategies for every $\eps>0$. Players move
simultaneously and observe the realized actions and states.
If a terminal is accessible from every live state, prescribed
play can be made to absorb almost surely after every history.
For the same public observations, the existence assertion is
equivalent to subgame-perfect $\eps$-equilibrium existence in
finite multiplayer concurrent reachability games. We also allow
signed terminal rewards if each player has an immediate exit
guaranteeing a nonnegative expected reward against all opponents'
profiles compatible with certain continuation. Failure of existence
would yield a continuous function of continuation payoffs at
each state. A finite-dimensional impossibility theorem rules
out such a family of functions using only the Nash equilibria
of the one-stage games.
\end{abstract}

\section{Introduction}

In a recursive game the players receive zero until play reaches
a terminal state. The terminal state determines their payoffs,
and play that never reaches a terminal pays zero. A recursive
game is positive if all terminal rewards are nonnegative.

We prove that every finite positive recursive game admits a
subgame-perfect $\eps$-equilibrium for every $\eps>0$. We allow
any finite number of players and states. At each live state the
players move simultaneously, and the distribution of the next
state can depend arbitrarily on their joint action. Players
randomize independently and observe the realized actions and
the state reached.

A unilateral deviation can lead to the same state as the
prescribed action. Since actions are public, the players can
use different continuations at these two histories. In a Nash
equilibrium, a continuation that deters a deviation may give
the other players strong incentives to abandon it once the
deviation occurs. In a subgame-perfect $\eps$-equilibrium, no player
can gain more than $\eps$ by changing her continuation strategy
after any history, including those of probability zero.

Even exact consistency of continuation payoffs from one stage
to the next can leave a promise unfulfilled. Suppose each
history carries a promised payoff equal to the payoff of a
one-stage Nash equilibrium given the promises at the successor
histories. Iterating these equations for $N$ stages expresses
the initial promise as the expected reward from absorption by
date $N$ plus the expected promise on paths still live then.
The second term need not vanish. We prove that whenever a
terminal is accessible from every live state, the subgame-perfect
$\eps$-equilibrium can be chosen to absorb almost surely after
every history.

The existence question has an equivalent formulation in terms
of reachability. Each player wants the play to visit her own
set of target states at least once. Targets can overlap, and
play may continue after some players have succeeded.
Section~\ref{reach} gives reductions in both directions and
explains why memoryless strategies need not suffice.

\paragraph{Related work.}
Flesch, Kuipers, Schoenmakers and Vrieze~\cite{FKSV} prove
existence of pure subgame-perfect $\eps$-equilibria in positive
recursive games with perfect information, where one player
controls the transition at each state. Kuipers, Flesch,
Schoenmakers and Vrieze~\cite{KFSV} allow signed rewards in a
class of perfect information games with deterministic transitions.
Our result allows several players to influence the transition
at the same state through simultaneous choices.

For two-player stochastic games, Vieille~\cite{VI,VII} proves
existence of equilibrium payoffs by a reduction to a class of
recursive games. With several players, Solan and Vieille~\cite{corr}
obtain stationary correlated equilibrium payoffs in positive
recursive games. Neyman~\cite{Neyman} proves existence of
lim-average $\eps$-equilibria in a model covering finite
stochastic games with observable mixed actions.

Schiffner~\cite[Theorem~1.1]{Sch} proves existence of uniform
equilibrium payoffs in all finite stochastic games with public
states and realized actions. For each $\eps>0$, one profile of
independent behavioral strategies works from every initial state
for all sufficiently long averages and all sufficiently patient
discounted evaluations. The distinction between initial states
and histories matters here. Starting the profile afresh at a
state can give different incentives from continuing it after
a history ending at that state. Theorem~\ref{main} bounds the
gain from deviating in every such continuation for the
undiscounted payoff of a positive recursive game.

An absorbing game has one live state. Solan~\cite{Solan} obtains
undiscounted equilibrium payoffs for three players. For arbitrarily
many players, Solan and Vieille~\cite{SV} join two pure profiles
that continue for certain when they differ in just one action.
They obtain undiscounted equilibrium payoffs when no connected
component is a product of action sets and all terminal rewards
are strictly positive.

Both papers of Solan and Vieille~\cite{corr,SV} use strict
positivity. The existence conclusion of \cite[Theorem~2.8]{SV}
extends to our convention by approximation. For rewards in
$[0,1]^I$, replace $r$ by $(1-\delta)r+\delta\mathbf 1$ on
absorption, with $0<\delta<1$. The graph is unchanged and every
profile's payoff increases by at most $\delta$ in each coordinate.
Thus a $\delta$-equilibrium of the perturbed game is a
$2\delta$-equilibrium of the original game. A convergent
subsequence of payoffs as $\delta\downarrow0$ gives an
equilibrium payoff.

\paragraph{Method.}
A common step in Schiffner's proof~\cite[Sections~3--7]{Sch}
and ours is to assign a cost to a proposed continuation payoff.
In both proofs, smoothing allows us to use Morse theory to
control how level sets meet. Schiffner tracks equilibria using
the equilibrium index. Here a parity argument suffices for the
continuation step.

The incentive requirements lead to different cost constructions.
After an action outside the prescribed support, Schiffner can
use a punishment that bounds the deviator's payoff by her
minmax value at the successor state plus a small error.
Subgame perfection also requires that the other players have
little to gain by abandoning the prescribed continuation.
We assign a price to each possible pair of action profile and
live successor state. On a finite tree we measure how closely
the players can deliver these prices by joining one-stage
equilibria. The sum of the errors must be small along every
branch, whereas survival need only be unlikely under prescribed
play. We use weights on the branches to track both requirements.
If existence fails, a recursion on these trees yields a continuous
function of price at each state. We call this family a ranking.
One inequality compares the rank of an equilibrium payoff with
the ranks of the continuation prices.

The second part rules out a ranking using only finite games.
At a common maximum the inequality forces strict incentives
to stay in a rectangle of actions. We follow prices towards
the thresholds at which a player can leave that rectangle
without loss. Across the level separating the maximum from these
thresholds, a continuation argument for Nash equilibria gives
a lower maximum, possibly on fewer states. The crucial step is
to recover a path to the new thresholds. This allows the descent
to repeat, while a smoothing argument makes the number of
possible maximum values finite.

\section{The game and the two steps of the proof}

Let $I$ be a finite set of $n\ge1$ players. The state space consists of
a nonempty finite set $S$ of live states and finitely many terminals. At
$x\in S$ the players simultaneously choose actions from finite
nonempty sets $A_i(x)$. The next state is drawn from a distribution
depending on $x$ and the action profile $a$. Both $a$ and the next
state are public. A behavioral strategy specifies a mixed action
after each finite live history, including each initial state.
Players randomize independently conditional on this history.

Live payoffs are zero. A terminal reached at date $\theta$ pays a fixed
nonnegative vector at each date from $\theta+1$ on. By scaling
we take these vectors in $K=[0,1]^I$. The payoff is the expected terminal vector,
with zero on perpetual play. Write $\gamma^h(\sigma)$ for the payoff
from a finite history $h$ under the profile $\sigma$. Subgame
perfection with error $\eps$ means that
\[
  \gamma_i^h(\tau_i,\sigma_{-i})\le \gamma_i^h(\sigma)+\eps
\]
for every player $i$, every continuation strategy $\tau_i$ and every
feasible live history $h$, including histories of probability zero
under $\sigma$. A history is feasible if all its transitions have
positive probability given the actions taken.

\begin{theorem}\label{main}
For every $\eps>0$ the game admits a subgame-perfect
$\eps$-equilibrium. If a terminal is accessible from every live
state by some finite path of actions and positive-probability
transitions, the equilibrium can be chosen to absorb almost surely
after every feasible live history.
\end{theorem}

The payoff criterion is the expected limit of average rewards.
For each fixed $h$ the result also gives incentives over all
sufficiently long finite horizons. Indeed, take error $\eps/2$
and write $\gamma_N^h$ for the expected average over the next
$N$ dates. By nonnegativity, for every deviation
\[
 \gamma_{N,i}^h(\tau_i,\sigma_{-i})\le
 \gamma_i^h(\tau_i,\sigma_{-i})\le
 \gamma_i^h(\sigma)+\eps/2 .
\]
Since $\gamma_N^h(\sigma)\to\gamma^h(\sigma)$, the gain is at
most $\eps$ for all large $N$, uniformly over deviations. The
horizon bound may depend on $h$ but can be chosen jointly for
the finitely many initial states.

A common horizon would follow from a uniform bound on expected
time to absorption. For instance, suppose prescribed play
absorbs within $m$ stages with probability at least $1/2$ after
every live history. The probability of surviving $km$ stages
is then at most $2^{-k}$, so the expected time to absorption is
at most $2m$. Thus $\|\gamma^h(\sigma)-\gamma_N^h(\sigma)\|_\infty
\le 2m/N$ uniformly in $h$. The construction in
Section~\ref{ranksec} bounds the probability of surviving each
finite tree, but the depths of those trees may vary.

\subsection*{One-stage games and rankings}

Write $P_{x,a}(t)$ for the probability of a live successor $t$,
$q_{x,a}$ for the probability of absorption, and $r_{x,a}$ for
the mean payment conditional on absorption when $q_{x,a}>0$.
We may use this mean on absorption since there are no subsequent
decisions. Call the finite arrays of action sets,
probabilities and means the \emph{stage data}. They are
\emph{accessible} if from every state there is a path of positive
live transitions to a profile with positive absorption probability.
For the results on rankings we assume each state has at least
one possible live outcome.

At $x$ a live outcome is a pair $\omega=(a,t)$ with
$P_{x,a}(t)>0$. Assign a price $z_\omega\in K$ to \emph{each}
such pair. The resulting finite stage game pays
\begin{equation}\label{pay}
 u(a)=q_{x,a}\widetilde r_{x,a}
             +\sum_{t\in S}P_{x,a}(t)z_{a,t}.
\end{equation}
Terms with zero coefficient are omitted. Prices for different
profiles leading to the same state can differ. At each profile
with $q_{x,a}>0$ the assigned terminal mean $\widetilde r_{x,a}$
may vary in $K$ near the original conditional mean $r_{x,a}$,
independently across profiles. For a stage Nash equilibrium $c$ set
\[
 y=\E_c u(a),\qquad \pi_{a,t}=c(a)P_{x,a}(t),\qquad
 q=1-\sum_\omega\pi_\omega .
\]
Let $\widehat\pi_\omega=\pi_\omega/(1-q)$ if $q<1$. If $q=1$
use the uniform distribution on the live outcomes as a convention.
For an array $h$ on these outcomes let
$\overline h=\sum_\omega\widehat\pi_\omega h_\omega$ and
$\osc h=\max h_\omega-\min h_\omega$.

A \emph{ranking} for the data is a family of continuous functions
$R_x:K\to\R$ and a number $s_0>0$ with the following property.
For every $x$, every choice of assigned means satisfying
$\|\widetilde r_{x,a}-r_{x,a}\|_\infty\le s_0$ whenever $q_{x,a}>0$,
every price assignment and every Nash equilibrium of \eqref{pay},
\begin{equation}\label{ranking}
 \boxed{\quad R_x(y)\ \ge\ q+\overline h
 \quad\text{whenever}\quad h_{a,t}\le R_t(z_{a,t})\ \ \forall(a,t),
                      \quad \osc h\le1 .\quad}
\end{equation}
For instance, if all live outcomes have rank at least $m$,
the constant test $h=m$ gives rank at least $m+q$ at the
equilibrium payoff. The freedom to use different tests on
different outcomes matters when a price is assigned to an
action that is never played.

\begin{proposition}[Construction]\label{construction}
Consider an accessible game with a strongly connected graph
of live transitions and a possible live outcome at each state.
If for some $\eps_0>0$ no subgame-perfect $\eps_0$-equilibrium
absorbs almost surely after every history, its stage data
admit a ranking.
\end{proposition}

\begin{theorem}[Finite-dimensional impossibility]\label{impossible}
Accessible stage data with a possible live outcome at each state
admit no ranking.
\end{theorem}

Only Proposition~\ref{construction} concerns strategies over time.
Theorem~\ref{impossible} concerns only the finite games
\eqref{pay} as their payoff entries vary. We prove the proposition
in Section~\ref{ranksec} and the theorem in
Sections~\ref{preparation}--\ref{return}.

\begin{proof}[Proof of Theorem~\ref{main} from these two results]
First suppose every state can reach a terminal. In a strongly
connected game Proposition~\ref{construction} and
Theorem~\ref{impossible} give the result directly unless some
state has no live outcome. In that case there is just one
state and the game ends in one stage. A Nash equilibrium exists
by Lemma~\ref{continuation} below.

In general put an edge $x\to t$ whenever $P_{x,a}(t)>0$ for
some $a$. Solve the strongly connected components in reverse
topological order with error $\eta=\eps/|S|$ in each. Treat a
move to a component already solved as absorption at its prescribed
entry payoff. Each component game is accessible since a path
interrupted on leaving the component has reached a terminal
there. Start the chosen continuation afresh on entry. Conditioning
on the first move out bounds the gain from a deviation by $\eta$
plus the largest error in a later component. This holds after
every history. Components cannot be revisited after departure,
so play absorbs almost surely and the total error is at most
$|S|\eta$.

Finally, the states from which no terminal is accessible are
closed under all actions. Make them terminal at zero and restore
arbitrary play there. This preserves payoffs under every profile
and every deviation, also when all live states are of this kind.
\end{proof}

\section{Constructing a ranking from finite trees}\label{ranksec}

Assume the hypotheses of Proposition~\ref{construction}. It
suffices to construct the required absorbing profile from any
one initial state, with the incentive bound at every feasible
history from that state. Indeed, strong connectivity lets us
choose a history from that state to each other initial state and
use the corresponding continuation. These histories may have
zero probability under the profile.

\subsection*{Joining one-stage equilibria}

Fix $s_0>0$ with $2s_0<\eps_0$. At each node of a finite tree
use a stage equilibrium as in \eqref{pay}, with assigned means
within $s_0$ of the originals. Include all feasible branches.
Absorption closes a path. At a live outcome we can stop, leaving an
open leaf with its assigned price, or start another stage game
at the successor $t$. On starting that game the discrepancy is
the sup norm distance from the assigned price to its equilibrium
payoff. Every finite tree has an open leaf, possibly of prescribed
probability zero.

At each node give the live outcomes weights satisfying
\begin{equation}\label{weights}
          0<b_\omega\le2,\qquad
                   \sum_\omega\pi_\omega b_\omega\le1 .
\end{equation}
Weights do not enter the stage payoffs. Along a path let $J$
be the sum of discrepancies and $W$ the product of the weights
on live transitions, starting at one. By \eqref{weights}, summing from the leaves
backwards gives
\begin{equation}\label{mass}
 \sum_{\text{open leaves }\ell}\Pr_c(\ell) W(\ell)\le1 ,
\end{equation}
where the probability uses the prescribed mixtures at the
successive nodes. Thus a large minimum product on all open
leaves makes survival unlikely. The cap of two lets us stop a path the first
time its product doubles, with a bound on the overshoot even
off the prescribed path.

\begin{lemma}\label{bound}
There are $\delta>0$ and $H\ge1$ such that every such tree
with $J\le\delta$ on every path has an open leaf with $W\le H$.
\end{lemma}

\begin{proof}
Suppose otherwise. Let $\mathcal R\subset S\times K$ be the set of
limits of root states and equilibrium payoffs of sequences of
trees with maximum $J$ tending to zero and minimum $W$ on open
leaves tending to infinity. Compactness gives a point of $\mathcal R$.

For any $(x,v)\in \mathcal R$ and $\eta>0$ there is a finite tree from
$x$ with entry payoff within $\eta$ of $v$, maximum $J\le\eta$,
and at each open leaf $(t,z)$ the bounds
\[
      W\ge2,\qquad
      \|z-v'\|_\infty\le2\eta\quad\text{for some }(t,v')\in \mathcal R .
\]
Indeed, let $H_j$ be the minimum product in the $j$th
approximating tree. Stop each live path the first time $W\ge2$.
Then $W\le4$ at the cut. Once $H_j>4$ each cut removes a
subtree. The minimum product from the cut to any open leaf of
that subtree is at least $H_j/4$, while the maximum remaining
discrepancy tends to zero uniformly over the cuts.
The subtree root labels must approach $\mathcal R$ uniformly, since otherwise
a subsequence of offending labels has a limit in $\mathcal R$. The
discrepancy at the cut costs at most another $\eta$.

Starting from a point of $\mathcal R$, repeat this construction at
every open leaf, using positive $\eta_j$ with arbitrarily
small sum in successive generations. The discrepancy between
generations is at most $2\eta_j+\eta_{j+1}$. On every path
the sum of all discrepancies is therefore at most
$D=4\sum_j\eta_j$. By \eqref{mass} the conditional probability
of surviving any one complete tree is at most $1/2$. Thus
absorption occurs almost surely, also from any history inside
a tree, since the rest of that tree is finite.

Write $Y(h)$ for the stage equilibrium payoff at a live
history $h$ in this infinite profile $\sigma$. Let
$\theta$ count stages from $h$ to absorption, $\widetilde r$
be the perturbed mean on absorption and $h_N$ the history
after $N$ further stages if still live. The stage inequality
is an equality under $\sigma$ and bounds a deviator's payoff
from above. Replacing each realized live price by the next
$Y$ costs at most the discrepancy on that branch. Iterating
under any unilateral deviation gives
\[
  \E_{\tau_i,\sigma_{-i}}^h
   \bigl[\widetilde r_i\mathbf 1_{\{\theta\le N\}}+
         Y_i(h_N)\mathbf 1_{\{\theta>N\}}\bigr]\le Y_i(h)+D .
\]
Under $\sigma$ the same expectation is at least $Y_i(h)-D$.
Its second term then vanishes in the limit by absorption.
Under a deviation the second term can be dropped from the
upper bound by nonnegativity, since perpetual play pays zero. Returning to the original means costs at most $s_0$
on each side, since only one terminal is paid. Thus for every
$h,i,\tau_i$,
\[
   \gamma_i^h(\sigma)\ge Y_i(h)-D-s_0,\qquad
   \gamma_i^h(\tau_i,\sigma_{-i})\le Y_i(h)+D+s_0 .
\]
Taking $2D+2s_0<\eps_0$ gives the contradiction.
\end{proof}

\subsection*{From the tree bound to a local average}

For positive costs $d_\omega$ at the live children, the
smallest possible worst ratio of cost to weight is
\[
 L_\pi(d):=\min_{b\text{ satisfying }\eqref{weights}}
          \max_\omega\frac{d_\omega}{b_\omega}
     =\max\left\{\sum_\omega\pi_\omega d_\omega,
                 \tfrac12\max_\omega d_\omega\right\}.
\]
Indeed, if all ratios are at most $L$, then $d_\omega\le Lb_\omega$
and \eqref{weights} gives both lower bounds on $L$. Taking
$b_\omega=d_\omega/L_\pi(d)$ attains the minimum. The second term
controls even outcomes of zero probability.
Take $C>1/\delta$ and start with $\psi^0_x(w)=1$. Define
\begin{equation}\label{iterate}
 \psi^{j+1}_x(w)=\min\left\{1,\
   \inf\left[C\|w-y\|_\infty+
      L_\pi\bigl((\psi^j_t(z_{a,t}))_{a,t}\bigr)\right]\right\},
\end{equation}
where the infimum is over the one-stage choices at $x$ used
in Lemma~\ref{bound}. The option of stopping costs one.
Since the first iterate is at most one, monotonicity of
the operator gives a decreasing sequence. Each iterate is
$C$-Lipschitz and the second term of $L_\pi$ gives the
lower bound $2^{-j}$ at step $j$.

In fact $\psi^j_x(w)\ge1/H$ throughout. Otherwise build a tree
starting from a strict violation. At a pending label $(x,w)$
with $k$ iterations remaining maintain
\[
                 \psi_x^k(w)<\frac{W}{H}(1-CJ).
\]
Here $J$ includes the initial discrepancy from $w$ to the
first chosen payoff once that payoff is chosen. Stop at
$W>H$. If $W\le H$ then $k\ge1$ since $\psi^0=1$.
Choose a stage from \eqref{iterate} satisfying the strict
bound with $d_{a,t}=\psi^{k-1}_t(z_{a,t})$. For
$j'=\|w-y\|_\infty$ we have
\[
  0<L_\pi(d)<\frac{W}{H}(1-CJ)-Cj'
               \le\frac{W}{H}\bigl(1-C(J+j')\bigr).
\]
Thus $J+j'<1/C$, even for paths ending at this stage.
Multiplying by $b_\omega=d_\omega/L_\pi(d)$ maintains
the strict bound at each live child. By depth $j$ every
open path has stopped with $W>H$, contrary to
Lemma~\ref{bound}.

\begin{proof}[Conclusion of the proof of Proposition~\ref{construction}]
Define $R_x=-4H\lim_j\psi_x^j$. The common Lipschitz bound gives
continuity, and $R_x\le-4$ by the lower bound just proved.
For any fixed stage choice, use \eqref{iterate} at $w=y$ and
pass to the limit. Multiplication by $-4H$ reverses the inequality
and turns the maximum in $L_\pi$ into a minimum. Hence for
$h_{a,t}\le R_t(z_{a,t})$ and $\osc h\le1$,
\[
 R_x(y)\ge\min\bigl\{(1-q)\overline h,\tfrac12\min h\bigr\}
                  \ge\overline h+q .
\]
Indeed $\overline h\le-4$ and $\min h\ge\overline h-1$.
This is \eqref{ranking}.
\end{proof}

\section{Preparing the ranking for descent}\label{preparation}

For the proof of Theorem~\ref{impossible}, fix accessible stage
data with a live outcome possible at each state and suppose a
ranking exists. From now on all comparisons are between Nash
equilibria of the finite games \eqref{pay}. We first strengthen
the ranking in two ways. Different supported prices will force
a strict increase, and each maximum value will identify a unique
price.

\begin{lemma}\label{rank}
There is a ranking $(f_x,s)$ with the following additional
properties.
\begin{enumerate}
\item In the ranking inequality
\begin{equation}\label{rankineq}
 f_x(y)\ \ge\ q+\overline h
 \quad\text{if}\quad h_{a,t}\le f_t(z_{a,t})\ \ \forall(a,t),
                      \quad \osc h\le1 ,
\end{equation}
the comparison is strict when $q=0$ and two live outcomes of
positive probability pay different prices.
\item Each $f_x$ is smooth on a neighborhood of $K$. On each
face of $K$ the corresponding inward coordinate derivative is
positive. All critical points in $K$ are nondegenerate. Critical
points of equal value, even at different states, have the same
price.
\end{enumerate}
\end{lemma}

\begin{proof}
Multiply the given ranking functions by four, writing
$R_x^*=4R_x$. By \eqref{ranking} applied to $h/4$,
\begin{equation}\label{linear}
 R_x^*(y)\ge4q+\overline h
 \quad\text{if}\quad h_{a,t}\le R_t^*(z_{a,t})\ \ \forall(a,t),
                     \quad \osc h\le4 .
\end{equation}
Set $s=s_0/2$. Let $u$ have a smooth density supported in
$[1/4,3/4]^I$. For $0<\theta<1$ define
\[
  D_u z=(1-\theta)z+\theta u,\qquad
  G_x(z)=\E_u R_x^*(D_u z).
\]
These functions are smooth on a neighborhood of $K$ by
convolution, since the averaging region stays in the interior.
Choose $\theta<s$ so small that
$|R_x^*(D_u z)-G_x(z)|\le1/2$ uniformly, by uniform
continuity.

Fix a stage game with $\|\widetilde r_{x,a}-r_{x,a}\|_\infty
\le s$ whenever $q_{x,a}>0$. For each draw of $u$, apply
$D_u$ to every price $z_{a,t}$ and every assigned mean
$\widetilde r_{x,a}$. Since the transition probabilities sum to one,
\[
 q_{x,a}D_u\widetilde r_{x,a}
    +\sum_t P_{x,a}(t)D_u z_{a,t}=
 D_u\!\left(q_{x,a}\widetilde r_{x,a}
    +\sum_t P_{x,a}(t)z_{a,t}\right).
\]
This common positive affine transformation preserves all Nash
equilibria and sends $y$ to $D_u y$. The transformed means
satisfy $\|D_u\widetilde r_{x,a}-r_{x,a}\|_\infty
\le\theta+s<s_0$. Given $h_{a,t}\le G_t(z_{a,t})$ with
$\osc h\le2$, apply \eqref{linear} in the transformed game to
\[
 h_{a,t}+R_t^*(D_u z_{a,t})-G_t(z_{a,t}).
\]
The oscillation is at most three. Averaging proves
$G_x(y)\ge\overline h+4q$.

Add the same strictly concave function to every $G_x$. For $0<\xi<1/4$ and $0<\beta_i<1$ take
\[
 f_x(z)=G_x(z)+\Phi(z),\qquad
 \Phi(z)=\frac{1}{2n}\sum_i
       \left(\sqrt{(z_i+\xi)(1-z_i+\xi)}+\beta_i z_i\right).
\]
Here $0\le\Phi\le1$. For the tests in \eqref{rankineq}
use $h_{a,t}-\Phi(z_{a,t})$ with $G$. Its oscillation is at
most two. Concavity at the mean payoff $y$ gives
\[
 f_x(y)\ge \overline h+4q+\Phi(y)
                   -\sum_\omega\widehat\pi_\omega\Phi(z_\omega)
            \ge \overline h+3q .
\]
When $q=0$ the last inequality is strict for distinct
supported prices. The inward derivatives of the square root
term at the two endpoints tend to infinity as $\xi\downarrow0$.
Choose $\xi$ to make all inward coordinate derivatives of
$f_x$ strictly positive, uniformly in $\beta$.

It remains to choose the linear term. Write
$f_x(z)=A_x(z)+b\cdot z$ with $b=\beta/(2n)$.
Choose $-b$ a regular value of all the maps $\nabla A_x$
on $K$. To see why this is possible, divide $K$ into cubes
of side $h=1/j$. On a cube containing a singular point
of $\nabla A_x$, expand the map there. Its linear part
has rank at most $n-1$, with a uniform $O(h^2)$ remainder.
The image is contained in a box of volume $O(h^{n+1})$
in suitable orthogonal coordinates. Summing over the cubes
shows that the critical values of each gradient map have
measure zero.

All critical points are now interior and nondegenerate,
and hence finite in number by compactness. In a neighborhood
of $b$ they are given by finitely many smooth branches
$z_j(b)$ by the implicit function theorem. No others appear
by compactness away from the original critical points.
At a critical value $c_j(b)=A_{x_j}(z_j(b))+b\cdot z_j(b)$
one has $\nabla_b c_j=z_j(b)$. Thus where two prices
differ, equality of their critical values lies on a regular
hypersurface and has measure zero. Avoid these exceptional
sets for all pairs.
\end{proof}

We call $f_t(z)$ the \emph{level} of price $z$ at $t$. We use
the following consequence of Lemma~\ref{rank} throughout.
If all live levels are at least $m$, then
\begin{equation}\label{support}
 \begin{aligned}
 f_x(y)&\ge m,\\
 f_x(y)=m\quad&\Longrightarrow\quad
 q=0,\quad z_{a,t}=y\ \text{and}\ f_t(y)=m
                   \quad\text{whenever }\pi_{a,t}>0 .
 \end{aligned}
\end{equation}
Indeed, use $h_{a,t}=\min\{m+1,f_t(z_{a,t})\}$ in
\eqref{rankineq}. Equality forces each supported level to equal
$m$, and strictness forces the supported prices to coincide.
Part~\textup{(ii)} makes all local maxima interior. Critical
points are isolated and form a closed subset of $K$, so there
are only finitely many of them.

\subsection*{Strict incentives at a critical price}

For each $(x,a)$ with $q_{x,a}>0$, fix
\[
 r^\circ_{x,a}\in\operatorname{int}K,\qquad
 \|r^\circ_{x,a}-r_{x,a}\|_\infty<s/4 .
\]
For the rest of the proof of Theorem~\ref{impossible} we set
$\widetilde r_{x,a}=r^\circ_{x,a}$ in \eqref{pay} unless we
specify a temporary change. All such changes keep the assigned
means within $s$ of the original $r_{x,a}$.

A rectangle of profiles is a product of nonempty sets of
pure actions. A mixture on a rectangle is always a product
distribution. The next lemma produces the rectangles at the initial
maximum and again at each lower maximum.
Its key estimate is \eqref{square}. A rare departure of
probability $Q$ raises the bound in \eqref{rankineq} by order
$Q$, while restoring indifference on the support costs only
$o(Q)$ in expected level.

\begin{lemma}\label{strict}
Fix a stage at $x$ with its assigned prices. Suppose
$f_x(v)=m$ at an interior price $v$. Let $\mathcal B$ be a set of
pure profiles with the following properties.
\begin{enumerate}
\item Every profile in $\mathcal B$ stays live for certain. Each of
its outcomes $(a,t)$ pays $v$, with $f_t(v)=m$ and
$\nabla f_t(v)=0$.
\item All live outcomes have level at least $m$. Every
profile outside $\mathcal B$ has positive probability of absorption
or of a live outcome of level strictly above $m$.
\end{enumerate}
If some stage equilibrium is supported in $\mathcal B$, there is
a rectangle $D\subseteq \mathcal B$ containing its support such that
every mixture on $D$ is an equilibrium and all actions outside
$D_i$ are strictly worse for $i$ against every mixture on
$D_{-i}$. If $\mathcal B$ itself is a rectangle, one can take $D=\mathcal B$.
\end{lemma}

\begin{proof}
Fix any equilibrium $c$ supported in $\mathcal B$. Each player earns
$v_i$. Call an action safe against $c_{-i}$ if it gives a
profile in $\mathcal B$ almost surely. We prove that no unsafe action
is tied and that the product of the safe action sets lies in $\mathcal B$.

Suppose either assertion fails. In the first case take a
single tied unsafe action and put $k=1$. In the second, take a collection
of safe actions, one per player in a subset of $I$, whose
substitution in $c$ gives positive probability to a profile
outside $\mathcal B$. Choose the subset minimal for this property.
Its size $k$ is then at least two. In both cases each of
the $k$ players independently substitutes the specified
action with probability $\alpha$, retaining her original draw
otherwise. With $p$ the resulting mixture, write
\[
             Q=\Pr_p(a\notin \mathcal B)=\zeta \alpha^k,\qquad \zeta>0 .
\]
Indeed no proper subset of the substitutions can leave $\mathcal B$.
Here $\zeta$ is the probability of leaving $\mathcal B$ when
all substitutions are made. The absorption probability satisfies
$q\le Q$ since all profiles in $\mathcal B$ stay live.

\paragraph{Keeping all supported actions indifferent.}
Let $Q_i(a_i)$ be the probability of leaving $\mathcal B$ when
$i$ chooses $a_i$ against $p_{-i}$. For every supported
action except the single substitution when $k=1$ we have
$Q_i(a_i)\le n\alpha$. Each such action is safe against $c_{-i}$,
so leaving $\mathcal B$ requires a rival substitution. On supported
profiles in $\mathcal B$, replace the price $v$ at every successor by
$v+\Delta(a)$, where the $i$th adjustment depends only on
$a_i$. For the indicated nonexceptional actions set
\begin{equation}\label{adjust}
 \Delta_i(a_i)=
 \frac{\sum_{a_{-i}:\,(a_i,a_{-i})\notin \mathcal B}
             p_{-i}(a_{-i})\,[v_i-u_i(a_i,a_{-i})]}
      {1-Q_i(a_i)} .
\end{equation}
For the exceptional action set $\Delta_i(a_i)=0$. Leave
the payments at supported profiles outside $\mathcal B$ unchanged.
Equation~\eqref{adjust} gives conditional payoff $v_i$ from
each nonexceptional action. The exceptional one already pays
$v_i$ since its opponents have not changed. These adjustments
are feasible for small $\alpha$ by interiority and
$|\Delta_i(a_i)|\le2Q_i(a_i)$ for nonexceptional actions.

On every unsupported pure profile $a$, multiply all live
prices and, when $q_{x,a}>0$, the assigned mean $r^\circ_{x,a}$
by $1-\tau$. Choose $0<\tau<\min\{1,s/2\}$ small enough to
keep all unused live levels at least $m-1/4$.
For $0<\alpha<1$ the support is fixed. Any unsupported action
now gives in the limit $\alpha\downarrow0$ at most
$(1-\tau)v_i<v_i$, by optimality at $c$. Thus for small
$\alpha$ the mixture $p$ is an equilibrium paying exactly $v$.

\paragraph{Comparing the costs and gains in level.}
From $\sum_{a_i}p_i(a_i)Q_i(a_i)=Q$ and the exceptional
adjustment being zero,
\begin{equation}\label{square}
 \sum_{a\in \mathcal B:\,p(a)>0} p(a)\|\Delta(a)\|_2^2
   \le 4\sum_i\sum_{a_i}' p_i(a_i)Q_i(a_i)^2
   \le 4n^2\alpha Q ,
\end{equation}
where the prime restricts to supported nonexceptional actions.
Since the gradients in \textup{(i)} vanish at $v$,
the new levels on these profiles are at least
$m-C_1\|\Delta(a)\|_2^2$ for some $C_1$, by Taylor's theorem.

Let $\pi_+$ be the probability under $p$ of a live outcome
whose level before the adjustments exceeds $m$. By
\textup{(ii)}, on each profile outside $\mathcal B$ the conditional
probability of absorption or such an outcome is positive.
Taking the minimum $d>0$ over these profiles gives
$q+\pi_+\ge dQ$.
Choose $0<\kappa\le1/4$ no larger than any positive excess
of an original level over $m$. For the live outcomes in
\eqref{rankineq} take
\[
 h_{a,t}=
 \begin{cases}
 m-1/4 & p(a)=0,\\
 m-C_1\|\Delta(a)\|_2^2 & p(a)>0,\ a\in \mathcal B,\\
 m+\kappa & p(a)>0,\ a\notin \mathcal B,\ f_t(z_{a,t})>m,\\
 m & \text{otherwise}.
 \end{cases}
\]
Its oscillation is at most one for small $\alpha$. As the
equilibrium still pays $v$, \eqref{rankineq} and
\eqref{square} give
\[
             0\ge q(1-q)+\kappa \pi_+-4C_1n^2\alpha Q .
\]
For small $\alpha$, $1-q\ge1/2$ and the first two terms total
at least $\kappa d Q$. This is a contradiction.

\paragraph{Extending to the rectangle.}
Let $D_i$ be the set of actions safe against $c_{-i}$.
We proved that $D=\prod_i D_i\subseteq \mathcal B$ and that all
other actions are strictly worse against $c_{-i}$. At any
equilibrium on $D$, the safe action sets contain $D_i$.
Their product lies in $\mathcal B$ by the argument just given,
so every action in these sets is also safe against the
original $c_{-i}$. The sets are therefore exactly $D_i$.
Strictness outside $D$ makes the equilibrium set relatively
open in the connected space of mixtures on $D$, since every
action in $D_i$ always gives $v_i$ there. It is also closed
and nonempty. This proves the claim, including the last
assertion since for rectangular $\mathcal B$ the safe sets are its
coordinate sets.
\end{proof}

\section{A common maximum and the exit thresholds}\label{system}

We specify the data that will be used repeatedly. Take a nonempty
set of states $E\subseteq S$ and at each $x\in E$ a rectangle
$D(x)=\prod_i D_i(x)$ of \emph{internal} profiles. Each internal
profile stays live in $E$ for certain. The directed graph of their
possible transitions on $E$ must be strongly connected.

Call every profile outside $D(x)$ an \emph{exit}. Fix an interior
price $y_{x,a,t}$ at every live outcome of every exit. The word
exit refers to the action profile. Play can still go to a state
in $E$, and the assigned price is evaluated by the function at
the actual successor. Only internal prices remain variable.
Write $u_x(a)$ for the exit payment in \eqref{pay} at these fixed
prices. For each player define
\[
 H_i=\max_{x\in E,\ a_i\notin D_i(x),\ a_{-i}\in D_{-i}(x)}
                         u_{x,i}(a_i,a_{-i}),\qquad
                   \max\varnothing=-\infty .
\]
At least one threshold is finite, since otherwise no path could
reach a terminal from $E$. Each finite threshold is in $(0,1)$.
Define
\[
 P=\{z\in K:z_i\ge H_i\ \forall i\},\qquad
 P^+=\{z\in K:z_i>H_i\ \forall i\},\qquad B=P\setminus P^+ .
\]
Thus at a common internal price in $P$, every mixture on
$D(x)$ is a stage equilibrium.

\paragraph{The conditions for descent.}
Take a centre $p\in P^+$ and numbers $l<M$. For $x\in E$
let $V_x$ be the connected component of $p$ in
$\{f_x>l\}$ in $K$. Require that
\begin{align}
       f_x(p)&=\max_{V_x} f_x=M  &&(x\in E), \label{maxcond}\\
       f_t(y_{x,a,t})&\ge M &&(\text{live outcomes of exits}).
                                                   \label{outsidecond}
\end{align}
Require also a path in $P$ from $p$ to $B$ contained in every
$V_x$. Call data satisfying these conditions admissible.
Open sets and boundaries in price space are relative to $K$.

\begin{lemma}\label{initial}
Admissible data exist.
\end{lemma}

\begin{proof}
At every state $t$ choose a global maximizer $p_t$ of $f_t$.
Let $M$ be the least of these maxima and $U$ the states attaining
it. By Lemma~\ref{rank} the $p_t$ for $t\in U$ are one
common interior price $p$.

Pay $p_t$ at every live outcome with successor $t$. At $x\in U$
take a stage equilibrium by Lemma~\ref{continuation} below.
Its payoff has level at most $M$ by the choice of $x$ and at
least $M$ by \eqref{support}. Equality forces every supported
profile to stay live in $U$ for certain. Apply Lemma~\ref{strict} to the set of all profiles
staying live in $U$ for certain.
Every other profile has positive probability of absorption or
of reaching a state of higher maximum. We obtain a rectangle
$D(x)$ with strict comparisons against every outside action.

Choose a closed strongly connected class $E$ for the transitions
of these rectangles on $U$. Such a class exists by taking a sink
in the finite graph of strongly connected components. Retain the assigned prices on exits. Then $p\in P^+$
by strictness. An exit can itself stay live in $U$ for
certain, which is why \eqref{outsidecond} allows equality.
Take $l$ below all values of the functions. Now $V_x=K$,
and a segment in the box $P$ joins $p$ to $B$.
\end{proof}

Since each $V_x$ is open, $M$ is a local maximum value.
There are finitely many such values. Fix admissible data with
the \emph{smallest} $M$. Our aim is to construct admissible
data with a smaller maximum, possibly on the same set of states.

\subsection*{Agreement and motion at a threshold}

Put $g(z)=\min_{x\in E} f_x(z)$. Whenever $z\in P$ and
$g(z)\le M$,
\begin{equation}\label{agreement}
                       f_x(z)=g(z)\qquad(x\in E).
\end{equation}
Indeed, pay $z$ on every internal outcome. At a minimizing state
use a mixture of full support on its internal rectangle.
The least live level is at least $g(z)$ by \eqref{outsidecond}.
Equality in \eqref{support} forces all internal successors
to have this same level. Strong connectivity gives the assertion.

At any $z\in P$ with $g(z)<M$, agreement holds on a
neighborhood of $z$ in $K$.
To see this, temporarily multiply the live prices of exits
and their assigned means $r^\circ_{x,a}$, when present, by
$1-\tau$ for small $\tau>0$.
This makes the exit comparisons strict at $z$ since the finite
thresholds are positive. All fixed live levels remain strictly
above $g(z)$. Both facts persist nearby, so the same minimizing
state argument works throughout a neighborhood. This perturbation changes only the stage payments.
In particular \eqref{agreement} uses the internal graph, the
rectangles and \eqref{outsidecond} and will apply to new data
even before we have found a path to the new thresholds.

\begin{lemma}\label{motion}
For $z\in B$ with $g(z)<M$ there is a direction $d$ such that
$z+\alpha d\in K\setminus P^+$ for all sufficiently small
$\alpha>0$ and $Dg(z)d>0$.
\end{lemma}

\begin{proof}
The function $g$ agrees locally with each $f_x$.
If $z$ lies on the boundary of $K$, move inward in a boundary
coordinate. This preserves a binding coordinate since all finite
thresholds are interior. The derivative is positive by
Lemma~\ref{rank}.

Otherwise choose a pure internal profile at some $x$ and a
unilateral exit of player $i$ attaining $H_i=z_i$ against it.
Write $u$ for the exit payment and $q_e$ for its absorption
probability. Pay $z$ on all internal outcomes. Keep the payments
on the chosen pair of profiles unchanged. On every other profile
multiply the live prices and any assigned mean $r^\circ_{x,a}$
by $1-\tau$ for sufficiently small fixed $\tau>0$. At the pure internal
profile every unilateral alternative except the chosen exit now
pays strictly less, since all coordinates of $z$ are positive.
Thus letting $i$ take this exit with probability $\alpha$
gives a stage equilibrium for small $\alpha>0$.

Put $m=g(z)$ and $\kappa=\min\{1/4,M-m\}>0$. All unused live
levels are at least $m-1/4$ if $\tau$ is small enough.
Use in \eqref{rankineq} the values $m$ on the prescribed
internal profile, $m+\kappa$ on live outcomes of the chosen
exit and $m-1/4$ elsewhere. This gives
\[
  f_x((1-\alpha)z+\alpha u)
    \ge m+\alpha q_e+
             \frac{\kappa\alpha(1-q_e)}{1-\alpha q_e}
    \ge m+\kappa\alpha .
\]
Consequently $d=u-z$ works, since $d_i=0$.
\end{proof}

\section{The separating level}

To descend from $p$ we need to know how many components can
meet at the same level. The separation of critical values in
Lemma~\ref{rank} is essential here.

\begin{lemma}\label{topology}
Let $F$ be a component of $\{f_x\ge a\}$. It is path connected
and relatively open in that set. At most two components of
$\{f_x>a\}$ meet $F$. Each such component is open in $K$,
path connected and contained in $F$.
\end{lemma}

\begin{proof}
At a regular interior point of level $a$ the implicit function
theorem gives arbitrarily small neighborhoods in which the weak
and strict upper sets are path connected, the latter dense in
the former. At a boundary point of $K$ of this level, use a
coordinate pointing into the cube. Its derivative remains
positive in a small box. Choose the transverse widths so small
that the opposite face has value strictly above $a$. Moving
towards that face gives the same conclusions.

There is at most one critical point of level $a$ at this state.
Near it smooth coordinates give
\[
                        f_x-a=\|u\|_2^2-\|v\|_2^2 .
\]
Indeed Taylor's formula at the critical point writes the
difference as $h^\top L(h)h$ with $L$ smooth symmetric and
$L(0)$ nonsingular. After diagonalizing $L(0)$, successive
completion of squares has nonzero pivots near zero. Rescaling
by the square roots of their absolute values gives the asserted
coordinates, with nonsingular derivative at zero. In small
coordinate balls the weak upper set is connected by radial
segments. The strict one has at most two components, as is
seen by contracting $v$ to zero.

Thus the weak upper set is locally path connected, as is the
open strict upper set. If two or more strict components lie
in $F$, the closure of each in $F$ must contain the critical
point. Otherwise that closure is relatively open at all of
its points by the regular local description, and would be
a nonempty proper closed and open subset of $F$. The local
bound of two proves the result.
\end{proof}

Define the best minimum level along a path to the thresholds by
\[
       \lambda=\sup_\gamma\min_{0\le t\le1}g(\gamma(t)),
\]
over continuous paths in $P$ from $p$ to $B$.
The path in the admissibility condition gives $\lambda>l$
by compactness. Also $\lambda<M$. Indeed $p$ is an isolated
strict local maximum by nondegeneracy and a small sphere about
$p$ separates it from $B$ at a strictly lower maximum.
Let $A$ be the component of $p$ in $\{z\in P:g(z)>\lambda\}$.
For $x\in E$ let $F_x$ be the component of $p$ in
$\{f_x\ge\lambda\}$. Since $\lambda>l$, $F_x\subseteq V_x$.
Thus $f_x\le M$ on $F_x$, with equality only at $p$ by
\eqref{maxcond} and separation of critical values.

\begin{lemma}\label{sides}
The closure of $A$ is contained in $P^+$. For every $x\in E$
the set $F_x\cap\{f_x>\lambda\}$ has exactly two components,
$A$ and a second component $G_x$. There exists a common price
$w^+\in\bigcap_{x\in E}G_x$ outside $P^+$.
\end{lemma}

\begin{proof}
The set $A$ is path connected since the strict upper set in
the box $P$ is relatively open. Thus $A$ misses $B$.
At a point $z\in\overline A\cap B$ one would have
$g(z)=\lambda$, since otherwise a short segment would complete
a path to $B$ strictly above $\lambda$. By Lemma~\ref{motion}
this is a regular point and there are arbitrarily close prices
outside $P^+$ with strictly higher level. Locally $g$ agrees
with every $f_x$. In one of the neighborhoods in the regular
case of Lemma~\ref{topology}, join a point of $A$ to such a
price strictly above $\lambda$. Stopping at first contact with
$B$ contradicts the definition of $\lambda$.

Consequently $A$ is open in $K$, and every point of its
boundary has $g=\lambda$ and hence $f_x=\lambda$ by
\eqref{agreement}. It follows that $A$ is a whole component
of $\{f_x>\lambda\}$ for each $x\in E$.

Take levels increasing strictly to $\lambda$ from below.
At each level take the component of $p$ in the weak upper set
of $g$ in $P$. These nested compact connected sets all meet
$B$ by the definition of $\lambda$. Their intersection is
connected, contains $p$ and meets $B$ at some $w$. Thus
$w\in F_x$ for every $x$, and $\lambda\le g(w)<M$ since
$w\ne p$. A short segment from Lemma~\ref{motion} at $w$
stays in all the $F_x$ by local agreement and gives a price
$w^+\notin P^+$ of level strictly above $\lambda$. This
provides a second component for every $x$. By
Lemma~\ref{topology} it is the only one besides $A$.
\end{proof}

\begin{lemma}\label{deterministic}
Every internal profile has a deterministic successor. At every
state at most one player has more than one internal action.
\end{lemma}

\begin{proof}
Suppose an internal profile has a nontrivial successor event
of probability $\theta\in(0,1)$, or two players at some state
each have two internal actions. In the second case let these
players mix independently and uniformly over two actions each.
Label the two actions of each by zero and one and take a match
as the event, with $\theta=1/2$. Fix the other players'
internal actions.

Take any $z,z'\in P$ with $g(z),g(z')\ge\lambda$. In the
first case prescribe the given pure profile. In either case
pay $z'$ on the event and $z$ otherwise on the support.
A unilateral switch within the mixing support preserves the
event probability. After a unilateral switch to an unused
internal action the player is identified by the public profile.
Assign at every successor whichever of $z,z'$ pays that player
less. Use either price on other unused internal outcomes.
All exit comparisons hold since the mean payoff is in $P$.
This is a stage equilibrium.

When $z\ne z'$ the two supported prices give
$f_x((1-\theta)z+\theta z')>\lambda$ by \eqref{rankineq}.
The same is true of $g$ by \eqref{agreement}, since if the
minimum were at most $\lambda$ all levels would agree there.
Repeated division in this fixed ratio and continuity therefore
keep the entire segment at level at least $\lambda$.
Each interior point has level strictly above $\lambda$ by
applying the same construction to a shorter subsegment with
that division point.

Apply this to $p$ and $w\in B$ in the proof of
Lemma~\ref{sides}. The segment up to $w$ lies in $A$
except possibly at $w$, contradicting
$\overline A\cap B=\varnothing$.
\end{proof}

\section{Selecting an equilibrium on the second component}

At the centre, all mixtures on the internal rectangle are
equilibria. As internal prices move to the other component we
need to retain at least one equilibrium on the same weak upper
set. The following parity argument lets us discard a part of
the equilibrium graph along the way. We call a set \emph{clopen}
if it is both open and closed in the space under consideration.

\begin{lemma}\label{continuation}
Consider a continuous family of finite games with fixed action
sets, indexed by $r\in[0,1]$. Let $\mathcal C$ be a relatively
clopen part of the graph of Nash equilibria. At $r=0$ suppose
its fiber consists of all mixtures on a rectangle, and all
actions outside the rectangle are strictly worse throughout
that face. Then its fiber at $r=1$ is nonempty. In particular
every finite game has a Nash equilibrium.
\end{lemma}

\begin{proof}
Let $X\subset\R^N$ be the product of the mixed action
simplexes, $\Pi$ the Euclidean projection onto $X$, and
$V_r(c)$ the vector, in player blocks, of pure action
payoffs against $c_{-i}$. On $Q=[-1,2]^N$ consider
\[
           F_r(u)=\Pi\bigl(\Pi u+V_r(\Pi u)\bigr).
\]
Its fixed points are exactly the equilibria. Indeed any fixed
point lies in $X$, where the projection inequality is
$V_r(u)\cdot(c-u)\le0$ for all $c\in X$, equivalent to
optimality in every block.

Let $Y$ be the stated face. The map $F_0$ sends a neighborhood
of $Y$ into $Y$. In each simplex, projection subtracts a
common scalar and takes positive parts, the scalar chosen to
give sum one. Indeed the resulting vector satisfies the
projection inequality, as the residual is constant on its
support and no greater elsewhere. At a point of $Y$ this scalar is the common
payoff of the player's rectangle actions, all of which are
best replies since every mixture on $Y$ is an equilibrium.
The outside coordinates before projection are strictly below
the scalar, so they still project to zero nearby.

Prepend a straight-line homotopy from a constant $c_0\in Y$
to $F_0$. Throughout this homotopy any fixed point near $Y$
lies in $Y$. On $Y$ the only fixed point before its end is
$c_0$ since $F_0$ is the identity there. Thus the fixed
points on $Y$ in this first homotopy together with
$\mathcal C$ are clopen in the combined fixed point graph.

Reparametrize the combined maps as $T_r$,
$0\le r\le1$. If the specified part misses the top, it is
a compact part of the zero set of $u-T_r(u)$, disjoint from
the remaining compact part. Choose disjoint open neighborhoods
of the two parts, the first missing the top. Approximate
$u-T_r(u)$ by affine interpolation on a fine triangulation
of $[0,1]\times Q$, obtained by subdividing small boxes into
simplexes. This is uniformly close by continuity and equals
$u-c_0$ on the bottom. For a sufficiently fine subdivision
and a sufficiently small target vector, all preimages of
the target lie in these neighborhoods and avoid the lateral
boundary, by compactness and $T_r(Q)\subset X\subset
\operatorname{int} Q$.

Choose the target outside the images of all simplexes on
which the affine map has rank less than $N$. This excludes
only a finite union of lower dimensional sets. Inside each
$(N+1)$-simplex the preimage, if nonempty, is a line segment
whose ends are interior to $N$-faces. Across interior faces
the segments pair up, since the restriction to a face met
by the target has full rank. Thus in each of the two
neighborhoods the number of unpaired ends on the boundary
of the prism is even. But the first has exactly one,
on the bottom at $c_0$ plus the target vector. This is
impossible.

For existence, interpolate the given game from one with a
strictly dominant action for each player, and use the whole
equilibrium graph.
\end{proof}

For each $x\in E$ put
\[
           M_x=\max_{z\in G_x} f_x(z),\qquad
           \rho=\min_{x\in E} M_x,\qquad
           U=\{x\in E:M_x=\rho\}.
\]
Each $G_x$ contains $w^+$, and its boundary has level
$\lambda$ since it is a component of $\{f_x>\lambda\}$.
Thus the maximum on its compact closure is attained in
$G_x$. It is a local maximum, attained at a unique interior
price $v_x$ by Lemma~\ref{rank}. By $p\notin G_x$
and uniqueness of the maximum on $F_x$,
\begin{equation}\label{descent}
                 l<\lambda<\rho\le M_x<M .
\end{equation}
All $v_x$ for $x\in U$ equal a common price $v$.

\begin{lemma}\label{selection}
Price every internal move to $t$ at $v_t$, keeping the fixed
exit prices. At each $x\in E$ some stage equilibrium pays
in $G_x$.
\end{lemma}

\begin{proof}
For each $t\in E$ take a path in $F_t$ from $p$ to $v_t$,
using Lemma~\ref{topology}. Vary the internal prices along
these paths simultaneously. At each parameter all live
levels are at least $\lambda$, hence so is the level at
$x$ of every equilibrium payoff. Equilibria paying in $F_x$
are relatively clopen in the equilibrium graph since $F_x$
is clopen in $\{f_x\ge\lambda\}$.

Call a mixture active if it gives positive probability
to an exit. Remove the active equilibria paying in $A$.
This part of the graph is also relatively clopen. It is
open by definition. Every active equilibrium has level
strictly above $\lambda$ by \eqref{support}, since exits
absorb or have live levels at least $M>\lambda$. Thus an
active limit cannot pay on the boundary of $A$. At an
inactive limit, some fixed outside action used along a
subsequence would still be a best reply against internal
play. Its user's payoff would be at most her threshold,
contrary to $\overline A\subset P^+$.

At the initial prices all live levels are at least $M$.
Any equilibrium paying in $F_x$ therefore pays $p$,
the only point there of level $M$. All active equilibria
paying $p$ have been removed since $p\in A$. The initial fiber that remains is exactly the
internal face, on which all outside actions are strictly
worse. Lemma~\ref{continuation}
gives an equilibrium in the remaining part at the final prices.

At those prices all equilibrium payoffs have level at least
$\rho>\lambda$. It remains to exclude an inactive equilibrium
paying in $A$. By Lemma~\ref{deterministic} at most one
player can mix on the internal face. Move her mixture
linearly to a single supported action, keeping the other
players fixed. All supported internal actions remain best
among internal actions for that player. The others have
only one internal action. Until and including first contact with the boundary of $A$,
exit comparisons are strict since $\overline A\subset P^+$.
Such contact would give an equilibrium payoff of level
$\lambda$, which is impossible. Yet the pure endpoint pays some
$v_t\in G_t$, outside $A$, since the successor is
deterministic. This also excludes an initially pure profile.
The selected payoff must therefore lie in $G_x$.
\end{proof}

\section{Returning to the thresholds at a lower maximum}\label{return}

Use the final prices of Lemma~\ref{selection}. For $x\in U$
the selected equilibrium pays in $G_x$ at level at most
$\rho$. All live levels are at least $\rho$, so equality
is necessary. Every supported profile is internal and leads
to $U$, since all other profiles absorb or have live prices
of level strictly above $\rho$.

The internal profiles at $x$ leading to $U$ form a nonempty
rectangle by Lemma~\ref{deterministic}. Apply Lemma~\ref{strict}
with this rectangle, price $v$ and level $\rho$. Its successors
are all in $U$, where $v$ is an interior local maximum.
Every action outside the new rectangle is therefore strictly
worse against every mixture on it.

On $U$ retain \emph{every} formerly internal move whose successor
belongs to $U$. These are exactly the moves in the new rectangles.
Choose a sink strongly connected component $T$ of this graph.
For $x\in T$, a formerly internal move to a state in $U$ was
retained and therefore leads to $T$ by closedness. Thus the
only formerly internal moves from $T$ that become exits lead
to $t\in E\setminus U$. Fix their prices at $v_t$, of level
$M_t>\rho$. Keep the old exit prices, whose levels are at
least $M>\rho$. Hence every live outcome of an exit now has
level strictly above $\rho$. Denote the new threshold box,
its strict part and its threshold boundary by $P_T,P_T^+,B_T$.
We have
\[
             v\in P_T^+,\qquad
             f_x(v)=\max_{G_x}f_x=\rho\quad (x\in T).
\]
Since $G_x$ is the component of $v$ in $\{f_x>\lambda\}$,
only the path requirement for admissibility remains.
The old path need not end on the new threshold boundary.
Instead we use the price $w^+$ shared by all the second
components, including those at states discarded in forming $T$.

\begin{lemma}\label{path}
There is a path in $P_T$ from $v$ to $B_T$ contained in
every $G_x$, $x\in T$.
\end{lemma}

\begin{proof}
Suppose no such path exists. Then
\begin{equation}\label{inbox}
                   G_x\subseteq P_T^+\qquad(x\in T).
\end{equation}
Indeed, otherwise join $v$ within that $G_x$ to a price
outside $P_T^+$ and stop at first contact with $B_T$.
Along the stopped path $\lambda<f_x\le\rho$. The minimum
over $T$ is at most $\rho$, so \eqref{agreement} for the
new rectangles gives equality of the functions on $T$.
Hence the path lies in every required component.

If $T=E$, all the former internal moves remain internal,
so \eqref{inbox} contradicts $w^+\notin P^+$ from
Lemma~\ref{sides}. Otherwise strong connectivity of the
former internal graph gives a formerly internal move
from $x\in T$ to $t\in E\setminus T$. Its fixed price
is $v_t$, of level $M_t>\rho$. We claim that
\begin{equation}\label{compare}
                   f_t(z)\le f_x(z)\qquad(z\in G_x).
\end{equation}

Fix $z\in G_x$. Before changing any price, apply
\eqref{agreement} for $T$ at $z\in P_T^+$. Thus
$f_s(z)=f_x(z)\le\rho$ for every $s\in T$.
Pay $z$ on every new internal outcome and replace the
payment on the specified move to $t$ by $z$ as well.
All other exit prices stay fixed. By
Lemma~\ref{deterministic} this move differs from an
internal profile in just one player's action. Mix it
with that internal profile with small positive probability.
The player making the choice is indifferent, and all her
other exit actions are strictly worse by \eqref{inbox}.
The other players have a single internal action, and their
strict exit comparisons persist for a small mixture.
This gives an equilibrium paying exactly $z$.

All internal payments have level $f_x(z)$, and all
unchanged exit prices have level strictly above $\rho$.
If $f_t(z)>f_x(z)$,
a supported payment would have level strictly above
the minimum, contradicting \eqref{support}. This proves
\eqref{compare}.

Now $w^+\in G_x\cap G_t$. Join $w^+$ to $v_t$ by a path
in $G_t$. At a first departure from $G_x$ the price $z_*$
would have $f_x(z_*)=\lambda$. Continuity and \eqref{compare}
would give $f_t(z_*)\le\lambda$, impossible in $G_t$.
Consequently $v_t\in G_x$ and
\[
                     \rho<f_t(v_t)\le f_x(v_t)\le\rho ,
\]
a contradiction.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{impossible}]
The data on $T$ with centre $v$, lower level $\lambda$
and maximum $\rho$ satisfy \eqref{maxcond} and
\eqref{outsidecond}. Lemma~\ref{path} supplies the path.
Thus the data are admissible with $\rho<M$ by \eqref{descent},
contradicting the minimal choice of $M$.
\end{proof}

\section{Signed terminal rewards and quitting games}\label{signed}

Suppose now that terminal rewards may have either sign. Keep
the payoff on perpetual play equal to zero. At $x$ call a pure
opponents' profile $a_{-i}$ \emph{compatible with certain
continuation} for $i$ if
\[
                       \min_{a_i} q_{x,(a_i,a_{-i})}=0 .
\]
An \emph{immediate exit} for $i$ at $x$ is a single mixed action
$e_i(x)$ that, against each such $a_{-i}$, gives absorption with
probability one and an expected reward to $i$ of at least zero.
There is no restriction on what this action does against other
profiles. In particular the condition is vacuous at a state
where every pure profile has positive absorption probability.

\begin{corollary}\label{signedcor}
If every player has an immediate exit at each live state, then
for every $\eps>0$ the game admits a subgame-perfect
$\eps$-equilibrium that absorbs almost surely after every
feasible live history.
\end{corollary}

\begin{proof}
Every state has a profile with positive absorption probability.
Indeed, if a profile continues for certain, a player can use her
exit against the others' actions there. Bound the absolute
terminal rewards by $L>0$. Replace every terminal vector $r$
by $(r+L\mathbf 1)/(2L)$, keeping perpetual play at zero.
Apply Theorem~\ref{main} with error $\eps/(2L)$ and take the
absorbing profile $\sigma$. After any history, every deviation
that also absorbs almost surely gains at most $\eps$ in the
original game, since the translation then cancels.

Fix a live history $h$, a player $i$ and an arbitrary deviation. Write
$\theta$ for the absorption date counted from that history,
$Z_i$ for the terminal reward, set to zero on perpetual play,
and $\Pr,\E$ for probabilities and expectations under the
deviation. Follow it for $k$ stages. If still live, play
$e_i(x)$ once at stage $k+1$ and then revert to $\sigma_i$.
This deviation absorbs almost surely by the guarantee on
$\sigma$ after every history.

Let $c>0$ be the smallest positive $q_{x,a}$ in the game.
Conditional on any history surviving through $k$, the opponents'
draw at $k+1$ has the same law under the two deviations. If
that draw is incompatible with certain continuation, every action
of $i$ in the original deviation absorbs with probability at
least $c$. Thus the probability of reaching stage $k+1$ and
facing such a draw is at most $\Pr(\theta=k+1)/c$. Against
compatible draws the exit has nonnegative expected payoff.
Against the remaining draws the entire continuation pays at
least $-L$. Comparing the truncated deviation with $\sigma$
therefore gives
\begin{equation}\label{truncation}
 \E[Z_i\mathbf 1_{\{\theta\le k\}}]
 \le \gamma_i^h(\sigma)+\eps+\frac{L}{c}\Pr(\theta=k+1).
\end{equation}
The last term tends to zero. Bounded convergence gives the
incentive inequality for the original deviation, including
when $\Pr(\theta=\infty)>0$.
\end{proof}

For signed rewards, averaging \eqref{truncation} over
$k=0,\ldots,N-1$ bounds a deviator's expected average payoff
by $\gamma_i^h(\sigma)+\eps+L/(cN)$. Starting with a smaller
error again gives a horizon bound for each fixed history.

\subsection*{Quitting games}

At each date each player continues or quits. If the set $D$ of
quitters is nonempty, the game ends with reward $r_D\in\R^I$.
Perpetual continuation pays $w\in\R^I$. Put $b_i=r_{\{i\},i}$.
A \emph{subgame-perfect equilibrium payoff} is a limit of
payoffs of subgame-perfect $\eps$-equilibria as $\eps\downarrow0$.

Schiffner~\cite{SchQ}, Otte~\cite{Otte} and Moustakas~\cite{QG}
obtain approximate Nash equilibria for arbitrary payoffs. The
ranking in Section~\ref{ranksec} extends the comparison in \cite{QG},
where a single price suffices because only one action profile
continues play. Ashkenazi-Golan, Krasikov, Rainer and
Solan~\cite{paths,APS} study subgame-perfect equilibrium payoffs
through absorption paths and recursive payoff sets. They ask
in \cite[Section~2.1]{APS} whether such payoffs exist for four
or more players when $w_i<b_i$ for every $i$. Moustakas~\cite{TR} proves the following corollary
independently by topological recurrence. That proof gives
periodic strategies and also allows several exit actions and
unsuccessful exit attempts.

\begin{corollary}\label{quitting}
For every $\eps>0$ there is a single subgame-perfect
$\eps$-equilibrium for all $w\le b$ coordinatewise. Under this
profile play ends almost surely after every history. These games
have a common subgame-perfect equilibrium payoff. Rewards for simultaneous
quitting are arbitrary.
\end{corollary}

\begin{proof}
Take $w=b$ and subtract $b$ from every outcome, including
perpetual continuation. The only compatible opponents' profile
is unanimous continuation. Quitting against it gives the quitter
zero, so Corollary~\ref{signedcor} applies. Restoring $b$ preserves
incentives. Lowering $w$ leaves prescribed payoffs unchanged in
every subgame and can only reduce the payoff of a deviation.
For errors $1/j$ the prescribed payoffs lie in the compact convex
hull of the $r_D$. A convergent subsequence gives the same
limit for all $w\le b$.
\end{proof}

In general quitting games a player may have several continue
actions. For positive recursive games of this form, Solan and
Solan~\cite{SS} obtain sunspot equilibria. Solan, Solan and
Solan~\cite{SSS} dispense with the public signal when at least
two players have a choice of continue actions. Theorem~\ref{main}
applies regardless of how many players have such a choice.

\section{Concurrent reachability games}\label{reach}

Consider a finite stochastic game with simultaneous moves, publicly
observed states and realized actions, and independent behavioral
strategies. Player $i$ maximizes the probability of ever visiting
her target $F_i\subseteq X$, where $X$ is the state space. Past
visits, including at the initial state, count in every subgame.

\begin{corollary}\label{reachcor}
Every such game admits a subgame-perfect $\eps$-equilibrium for
every $\eps>0$. For each fixed player set this existence assertion
is equivalent to the first assertion of Theorem~\ref{main}.
\end{corollary}

\begin{proof}
\emph{Solving the reachability game.}
Let $J(x)=\{i:x\in F_i\}$ and let $A$ be the union of $J(x)$
over all states visited so far. Put $\delta=\eps/n$. Solve the
layers $A$ in decreasing order of size. Write $V_i^A(x)$ for
the prescribed probability of success upon entry at $x$ with
set $A$, including past successes. For $A=I$ prescribe arbitrary play.

For $A\subsetneq I$ take as live states all $x$ with
$J(x)\subseteq A$, skipping empty layers. Keep the actions and
transition law. A move to $t$ stays live if $B=A\cup J(t)$
equals $A$. Otherwise it reaches a terminal paying
\[
  r_i^A(t)=\begin{cases}
    0          & i\in A,\\
    1          & i\in B\setminus A,\\
    V_i^B(t)   & i\notin B .
  \end{cases}
\]
Players in $A$ are thus indifferent even if play never leaves
the layer. Choose a subgame-perfect $\delta$-equilibrium of
this auxiliary game by Theorem~\ref{main}. Start with $A=J(x)$
at the initial state $x$. Within a layer, use the full public
history since entry. Whenever $A$ grows, start the prescribed
continuation for $(t,B)$ afresh.

At every history in layer $A$, a deviation gains at most
$(n-|A|)\delta$. This is clear for players in $A$, settling
the case $A=I$. For $i\notin A$, follow the deviation until
the first increase of $A$, then revert. At an increase the
auxiliary reward equals the expected continuation payoff, and
without an increase $i$ receives zero. Thus the gain from this
truncated deviation is at most $\delta$, even after an off-path
history within the layer. Conditional on any history of first
increase, continuing to deviate can add at most
$(n-|B|)\delta\le(n-|A|-1)\delta$ by induction.

\emph{Representing terminal rewards by targets.}
Following Hansen and Raskin~\cite[Section~3]{HR}, replace each
normalized terminal vector $r\in[0,1]^I$ by a lottery over
absorbing copies indexed by $D\subseteq I$. Include each $i$
independently in $D$ with probability $r_i$. Let $F_i$ consist
of exactly the copies with $i\in D$. Splitting the incoming
transition reveals no new information before absorption. At
every live history, the probability of reaching $F_i$ equals
the original expected reward to $i$ under every profile and
every unilateral deviation. Restricting the reachability
equilibrium to live histories proves the converse.
\end{proof}

Chatterjee, Jurdzi\'nski and Majumdar~\cite[Theorem~1]{CJM}
claimed existence of memoryless $\eps$-Nash equilibria.
Chatterjee's erratum~\cite{erratum} identifies a gap in the proof.
For ordinary $\eps$-Nash equilibria, existence follows from
Schiffner~\cite{Sch}.
Pay $i$ the stage reward $\mathbf 1_{\{i\in A\}}$ at state $(x,A)$.
Expected averages converge to the reachability probability, so
for the fixed uniform profile we can pass to the limit in the
incentive inequality against each deviation.
Corollary~\ref{reachcor} gives the bound after every history.

Memoryless strategies can fail even on $(x,A)$. As Hansen and
Raskin~\cite[Section~3]{HR} observe, the lottery transfers the
three-player example of Flesch, Thuijsman and Vrieze~\cite[Theorem~3.2]{FTV}
to reachability. Divide their rewards by three before applying
the lottery. Until absorption $A$ is empty, so a memoryless
$\eps$-Nash equilibrium would induce a stationary $3\eps$-Nash
equilibrium in their game, impossible for all sufficiently small
$\eps$.

\paragraph{Acknowledgment.}
The author used OpenAI's Codex to help develop and check arguments
and revise the manuscript.

\end{document}